\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,array,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{link}{RGB}{168,24,36}
\definecolor{cite}{RGB}{0,62,168}
\definecolor{url}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,linkcolor=link,citecolor=cite,urlcolor=url,
 bookmarksnumbered=true,pdflang={en},pdfauthor={Santiago Pineda Montoya},pdftitle={From a discrete Frobenius matrix to cyclotomic weight branches}]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}

\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Qp}{\mathbb Q_p}

\newcommand{\OO}{\mathcal O}
\newcommand{\wt}{\omega_p}
\newcommand{\vp}{v_p}
\newcommand{\G}{\mathcal G}

\newcommand{\tr}{\mathsf t}

\newcommand{\floor}[1]{\lfloor #1\rfloor}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Fp}{\mathbb F_p}

\title[From discrete Frobenius to weight branches]{From a discrete Frobenius matrix to cyclotomic weight branches in Apéry towers}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\date{26 December 2026}
\definecolor{dpine}{RGB}{0,104,100}
\definecolor{dsea}{RGB}{35,84,154}
\definecolor{dink}{RGB}{20,49,69}
\definecolor{doak}{RGB}{162,85,19}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\makeatletter
\g@addto@macro\@setauthors{%
  \par\nobreak\vskip .45em
  \noindent\hbox to\textwidth{\hfil\normalfont\small\itshape Research Manuscript\hfil}\par\nobreak}
\makeatother
\begin{document}
\begin{abstract}
The fourth Taylor coefficient of the upper right entry of the
triangular Apéry transfer is a cyclotomic $p$-adic $L$-value up to an
explicit factor. We ask how much of the branch through this value
is determined by the transfer. For a rational companion step with an
isolated projective singularity, finitely many exact samples of the
analytic intertwiner recover the step and its dilated product.
A logarithmic primitive of the recovered denominator, followed by
character projection, gives all compatible weights. In the three
balanced Cooper rows the logarithm of the determinant supplies a
second construction. Direct interpolation of the triangular entry
faces a different arithmetic constraint. Its leading factorial
residues involve $L_p(1,\chi_{12})$, and two prime divisibilities
control a full denominator at weights $p^a+3$. Three families of
weights and a finite modular census establish unbounded denominators
in the class of four for every prime $5\le p\le20\,000\,000$.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\raggedbottom
\section{What can one recover from the transfer?}\label{intro}
A single special value can arise in two quite different ways. It may
be the first member of a family obtained by reading successive Taylor
coefficients in one residue class. It may also appear because the
recurrence contains a product over units from which a family can be
constructed. These explanations agree at the initial weight and make
very different predictions at large weights. The triangular
Apéry-like sequence lets us test them against the same data.

Explicit Frobenius structures for hypergeometric equations \cite{Kedlaya,AH} provide a useful comparison. There the equation is part of the input. Our observations are entries of a transfer. We must first recover a rational recurrence step and specify the shift that produces the required conductor. Only then can one apply the character calculation familiar from $p$-adic interpolation \cite{KL,Zhao}. The determinant construction provides a second way of checking this normalization.

For the triangular sporadic sequence $(\zeta)$ let $A(0)=1$, $A(1)=3$ and
\begin{equation}\label{rec}
 (n+1)^3 A(n+1)=(2n+1)(9n(n+1)+3)A(n)+27n^3A(n-1).
\end{equation}
Let $p\ge5$, $\psi=\chi_{-3}$, $\chi=\psi(p)$ and let $\wt$ denote the Teichmüller character. Write $X_n=(A(n),A(n-1))^{\tr}$. The input from \cite[Theorems 2.1, 9.5 and 13.2]{II} is an invertible analytic transfer $T(n)X_n=X_{pn}$ with the shift identity below. Its normalized first row is
\begin{align}
 e_1^\tr T(y)&=(A_*(py),B_*(py)),&
 (A_*(z),B_*(z))&=\sum_{i\ge0}(A_i,B_i)z^i,\label{row}\\
 (A_3,B_3)&=(\alpha,0),&
 (A_4,B_4)&=(0,\delta_p),\qquad
 \delta_p=\frac{27\chi}{2} L_p(4,\psi\wt^{-3}).\label{old}
\end{align}
Here $A_0=1,B_0=0$, and both positive degrees below three vanish. The series $A_*,B_*$ in this paper include the initial terms as in \eqref{row}. Appending a zero digit acts by $T$.
The coefficient $B_4$ is the first possible contribution of the
preceding term in this coordinate. Observing more heights improves
our knowledge of that contribution. It gives no rule by itself for
varying the exponent in the $L$-value. This leads to two questions.
\begin{enumerate}
\item Given the matrix in its recurrence basis, with no additional hypergeometric observations, can one recover the entire weight branch passing through \eqref{old}?
\item Does the raw sequence $B_{4+i(p-1)}$ itself interpolate the branch, possibly after multiplication by a fixed nonzero rational function of the weight?
\end{enumerate}

\begin{introtheorem}[Triangular application]\label{main}
Assume the preceding inputs and the local gluing identity of \cite[Section 2]{II} recalled below. The samples $T(1),\ldots,T(42p+35)$ in exact arithmetic suffice for the following reconstruction.
\begin{enumerate}
\item One obtains the companion step, its $p$-step product and its minimal common denominator. The linear system uses the order bound $e\le3$ in the companion form. It uses no prescribed numerator, poles or character.
\item Let $W$ be the recovered denominator with $W(0)=1$. Form
\[
 D(X)^3=W(X)/(1+X)^3,\quad D(0)=1,\qquad
 g(X+1)-g(X)=\log_p D(X),\quad g(0)=0 .
\]
The character is the quadratic character of the square class of the recovered constant $c=-27$. The translated and corrected logarithm $\mathcal H_\psi$ of $g$ specified in \eqref{projector} satisfies, for every even $j\ge2$,
\begin{equation}\label{master}
 \frac{j}{p^j}[X^j]\mathcal H_\psi(X)=3^j L_p(j,\psi\wt^{1-j}).
\end{equation}
In particular $[X^4]\mathcal H_\psi=\frac32\chi p^4\delta_p$. The coefficients with $j=4+i(p-1)$ determine every finite jet of the integral Iwasawa series in \eqref{G}.
\item At $p=5$ the raw coefficients satisfy
\begin{equation}\label{infinite}
 \vp(B_{5^a+3})=-\frac{5^a-1}{4}\qquad(a\ge1).
\end{equation}
Thus no fixed nonzero rational function of the weight multiplying these coefficients can give a bounded sequence on this progression.
\end{enumerate}
\end{introtheorem}

At $p=5$, \eqref{infinite} gives $v_5(B_8)=-1$ and
$v_5(B_{28})=-6$. Both indices lie in the same weight class as
four. The branch obtained from \eqref{master} has bounded values
there. The difference can thus be seen in one row at a single
prime, before making any comparison across primes.

Here recovery means a deterministic construction on a specified class of matrices. The uncolored denominator is universal once the order and $p$ are fixed. If those data and the conductor are already supplied, classical character sums are a shorter computational route. The inverse theorem determines the denominator and the recurrence from observations, and the factorial calculation obstructs a more literal interpretation of \eqref{old}.

The arithmetic distinction already appears at the two exceptional quartic primes of \cite{II}. For $p=185641$ and $1646149$ the quartic coefficient vanishes modulo $p$, while
\[
      \vp(B_{p^a+3})=-\frac{p^a-1}{p-1}\qquad(a\ge1).
\]
The reason is a real quadratic Euler quotient from the critical points of the triangular summation. It involves the character of conductor twelve, even though the original quartic period has conductor three. Theorems~\ref{criterion} and \ref{census} quantify this distinction.

\subsection{Dependencies and comparison}
The existence and bounds of the sporadic transfers are supplied by \cite{I,II}. We do not reprove their underlying hypergeometric reductions. Sections~\ref{rigid}--\ref{finite} concern arbitrary solutions of a displayed difference identity. The occurrence of $p$-adic gamma factors and their character transforms is classical. See \cite{KL,Washington,AH,Kedlaya}. In particular \cite[Theorems 2.2 and 2.5]{AH} already give the beta expansion and its transform. The fifteen-row digit theory and leading quadratic defects are discussed in \cite{PM}. The earlier inverse calculation \cite{IV} reconstructs a single transfer coefficient from heights and recovers branches from a separately observed logarithmic block. The issue here is constructing that block directly from the matrix and determining the behavior of its higher unprocessed coefficients. We use analytic Iwasawa series of Dirichlet characters throughout.

\begin{introtheorem}[Scalar observations in the Cooper rows]
For any of the three balanced Cooper steps at $p\ge5$, assume
the shift and determinant-unit hypotheses of Section~\ref{cooper}.
Write $\ell$ for the logarithm of the determinant divided by
its constant term and $g$ for the normalized logarithmic
primitive there. For odd $j\ge3$,
\[
 [X^j]\ell(X)=
 \begin{cases}
 (3^j-3)[X^j]g(X)&s_7,\\
 (4^j-2^j-2)[X^j]g(X)&s_{10},s_{18}.
 \end{cases}
\]
Thus the determinant alone determines all these odd coefficients.
\end{introtheorem}
Theorem~\ref{det} proves the identity and gives the corresponding
character projections.

\section*{Proof strategy and dependencies}
The shift equation contains two different sources of information. Its singularities identify the rational step, while its determinant forgets the order of the factors in a product. In the first approach we recover the denominator before asking which character to apply. In the Cooper rows the second approach directly produces the odd coefficients of a factorial logarithm. Section~\ref{cooper} is the source of the one-step determinant extraction used later in \cite{IX}.

The raw off-diagonal entry poses a more restrictive question. Even if a rational operation recovers a bounded measure from the entire matrix, one cannot infer boundedness of the original coefficients. The last part of the paper computes an explicit denominator obstruction. \cite{VI} develops the corresponding radius test. \cite{VII} asks how much of a single entry still determines the original matrix.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.94cm,y=-1.86cm,
    box/.style={rounded corners=2.2pt,inner xsep=2pt,inner ysep=3pt,
     text width=4.18cm,minimum height=1.19cm,align=center,font=\footnotesize,
     line width=.6pt,draw=dpine,fill=dpine!6,text=dink},
    I/.style={box,draw=dsea,fill=dsea!5,dashed},
    R/.style={box,draw=dink,line width=1.1pt,fill=dpine!13},
    S/.style={box,draw=doak,fill=doak!9},
    arrow/.style={-{Stealth[length=1.8mm]},draw=dink,line width=.62pt}]
\node[I] (n1) at (0,0) {\textbf{Companion equation}\\[-1pt]Section~\ref{rigid}};
\node[I] (n2) at (1,0) {\textbf{Balanced determinant}\\[-1pt]Section~\ref{cooper}};
\node[I] (n3) at (2,0) {\textbf{Triangular entry}\\[-1pt]Equation~\eqref{row}};
\node[box] (n4) at (0,1) {\textbf{Step rigidity}\\[-1pt]Thm.~\ref{syzygy}, Prop.~\ref{samples}};
\node[box] (n5) at (1,1) {\textbf{Odd logarithm}\\[-1pt]Theorem~\ref{det}};
\node[box] (n6) at (2,1) {\textbf{Factorial test}\\[-1pt]Thms.~\ref{pole:law}, \ref{criterion}};
\node[R] (n7) at (0,2) {\textbf{Character projection}\\[-1pt]Section~\ref{projection}};
\node[R] (n8) at (1,2) {\textbf{Weight series}\\[-1pt]Section~\ref{weights}};
\node[S] (n9) at (2,2) {\textbf{Prime range}\\[-1pt]Theorem~\ref{census}};
\draw[arrow] (n1) -- (n4);
\draw[arrow] (n2) -- (n5);
\draw[arrow] (n3) -- (n6);
\draw[arrow] (n4) -- (n7);
\draw[arrow] (n5) -- (n8);
\draw[arrow] (n7) -- (n8);
\draw[arrow] (n6) -- (n9);
\end{tikzpicture}
\caption{Two recovery procedures and a separate obstruction to raw interpolation. The right column is specific to the triangular entry.}\label{route:V}\end{figure}

\section{Rigidity from one nonintegral orbit}\label{rigid}
Let $K$ be a characteristic-zero field, $F=K(y)$ and $\sigma f(y)=f(y+1)$. Work in a difference field containing $F$, for instance $\Frac(\Qp\langle y\rangle)$ with $K=\Qp$, where translation acts invertibly. For $T$ invertible assume
\begin{equation}\label{inter}
 \sigma(T)L=C T,\qquad
 L(y)=\frac1{(y+1)^e}\begin{pmatrix}Q(y)&-R(y)\\(y+1)^e&0\end{pmatrix},
 \qquad C(y)=L(py+p-1)\cdots L(py).
\end{equation}
Assume $e\ge1$, $\deg Q,\deg R\le e$, $Q\ne0$, and
\begin{equation}\label{rcond}
 R(0)=0,\quad R(n)\ne0\ (n\in\Z\setminus\{0\}),\quad
 R(n-1/p)\ne0\ (n\in\Z).
\end{equation}
Any integer dilation $q\ge2$ may replace $p$ in the algebraic results of this and the next section, with \eqref{rcond} modified accordingly.

\begin{lemma}[Poles in the matrix]\label{poles}
The minimal common denominator of the reduced entries of $C$, up to a constant, is $W_*(y)=\prod_{r=1}^p(py+r)^e$. Every pole has exact order $e$. At $y=-r/p$ for $1\le r<p$ the determinant has order $\nu-e$ where $\nu=\ord_0 R$.
\end{lemma}
\begin{proof}
Put $x=py$ and localize at $x=-r$. Only $L(x+r-1)$ has a denominator zero. Its leading matrix is $e_1(Q(-1),-R(-1))$, which has rank one. Every factor on its right is regular and invertible. For $r<p$ the next factor on its left has value $L(0)$ and sends $e_1$ to $(Q(0),1)^\tr$. All remaining left factors are regular and invertible. For $r=p$ there is no left factor. The determinant formula follows by multiplying $R(x+i)/(x+i+1)^e$ over $0\le i<p$. At an interior point exactly one numerator and one denominator vanish.
\end{proof}

For a rational invertible matrix $P$ put
\[
 s_z(P)=\ord_z\det P-2\min_{i,j}\ord_z P_{ij}.
\]
This number is unchanged under scalar multiplication and under multiplication on either side by matrices invertible over the local ring at $z$. Indeed such matrices and their inverses preserve the minimum order and have unit determinant. Upon rescaling $P$ to minimum order zero, $s_z$ is the order of its determinant. It is nonnegative and vanishes precisely when $P$ can be rescaled to a local invertible matrix. We use $\sim$ for equality up to a nonzero scalar.

\begin{lemma}[Isolated orbit]\label{orbit}
There is no $P\in\GL_2(F)$ with $\sigma(P)L\sim CP$.
\end{lemma}
\begin{proof}
On the orbit $z_0+\Z$ of $z_0=-1/p$, condition \eqref{rcond} makes $L$ locally invertible everywhere. The arguments of the factors of $C$ at $z_0+n$ are $pn-1,\ldots,pn+p-2$. They meet $-1$ or $0$ only for $n=0$. Thus $C$ is locally invertible away from $z_0$, and $s_{z_0}(C)=e+\nu>0$ by Lemma~\ref{poles}. At every other point of the orbit the proposed identity implies $s_{z+1}(P)=s_z(P)$. These numbers have finite support for rational $P$. Propagation from the two ends gives $s_{z_0}(P)=s_{z_0+1}(P)=0$. At $z_0$ the identity now contradicts $s_{z_0}(C)>0$.

This argument uses the rational matrices in the proposed identity only. There is no evaluation of the analytic transfer outside its disc.
\end{proof}

\begin{lemma}\label{direction}
The projective direction of $T e_1$ is not rational over $F$.
\end{lemma}
\begin{proof}
If $T e_1=f v$ for $v\in F^2$, the second column of \eqref{inter} gives $Te_2=\sigma(f)w$ for $w=L_{12}C^{-1}\sigma(v)\in F^2$. These two directions are independent. The first column now gives
\[
 C v=L_{11}\frac{\sigma(f)}{f}\sigma(v)
              +\frac{\sigma^2(f)}{f}\sigma(w).
\]
Since $\sigma(v),\sigma(w)$ form a rational basis and $L_{11}\ne0$, $\sigma(f)/f$ is rational. Then $T=fP$ with $P=(v,(\sigma f/f)w)$ rational invertible, contrary to Lemma~\ref{orbit}.
\end{proof}

\begin{theorem}[Polynomial recovery in the companion basis]\label{syzygy}
Solve the linear equation in polynomial matrices
\begin{equation}\label{solve}
         T(y+1)U(y)=V(y)T(y),\qquad U_{22}=0 .
\end{equation}
All solutions are polynomial multiples of $(W_* L,W_* C)$. The least degree of a nonzero pair is $ep$ and that space of pairs is one-dimensional. For such a pair,
\[
 L=U/U_{21},\qquad C=V/U_{21},\qquad W=U_{21}/U_{21}(0).
\]
\end{theorem}
\begin{proof}
Let $w=U_{21}$. The bottom row of $U-wL$ is zero, so for a rational row $u$,
\[
 V-wC=(\sigma T)e_1\,u T^{-1}.
\]
If $u\ne0$ a nonzero column on the left makes the direction of $(\sigma T)e_1$ rational. Translation back contradicts Lemma~\ref{direction}. Thus $U=wL,V=wC$. Lemma~\ref{poles} forces $W_*\mid w$. Conversely $W_*L,W_*C$ have polynomial entries of degrees at most $ep$, since the matrices are bounded at infinity. The bottom left entry has degree exactly $ep$. This proves all claims.
\end{proof}

\subsection{What is specific to the recurrence?}
For the homogeneous rows $R(y)=cy^e$ and $Q(-1-y)=(-1)^eQ(y)$, the leading matrices of the poles carry more information than their locations. Put $M_r(x)=L(x+r-1)\cdots L(x)$ and $M_0=I$. Define $X_r=M_r(0)e_1$, so $X_0=e_1$.
\begin{proposition}\label{marked}
For $1\le r\le p$,
\[
 \lim_{x\to0}x^e M_p(-r+x)=(-r)^e X_{p-r}
                          \big(A(r),-cA(r-1)\big).
\]
Here $A(r),A(r-1)$ are the entries of $X_r$. Thus both projective seed directions appear in the pole matrices.
\end{proposition}
\begin{proof}
For $J=\left(\begin{smallmatrix}0&1\\1/c&0\end{smallmatrix}\right)$ direct multiplication gives $L(-1-y)=cJ L(y)^{-1}J^{-1}$. Reversing the order of the first $r$ steps gives
\[
 M_p(-r+x)=M_{p-r}(x)c^r J M_r(-x)^{-1}J^{-1}.
\]
The determinant of $M_r(-x)$ is $c^r(-x/(r-x))^e$. Also $M_r(0)=X_r e_1^\tr$ for $r\ge1$ because $L(0)e_2=0$. Substitution of the adjugate gives $J\adj(M_r(0))J^{-1}=e_1(A(r),-cA(r-1))$. The limit follows, including $r=p$.
\end{proof}

\section{Finite observations and precision}\label{finite}
Suppose $T(n)$ is defined and invertible at every positive integer and satisfies \eqref{inter} there. We use meromorphic functions on the closed unit disc, so an equality on a tail of the positive integers is an identity by density after clearing denominators.

\begin{proposition}[A uniform termination bound]\label{samples}
Let $e\le E$ with $E$ given. For degree at most $d$ it suffices to impose \eqref{solve} at $n=1,\ldots,N$ where
\begin{equation}\label{bound}
             C_0=E(p+1),\qquad N=4d+10 C_0+4 .
\end{equation}
Thus with $d=Ep$ the least degree of a nonzero solution and the pair at that degree are determined by $T(1),\ldots,T(N+1)$. The system has $7(d+1)$ unknowns at this upper degree.
\end{proposition}
\begin{proof}
Use column vectorization $w=\operatorname{vec}T$ and put $K_0=L^{-\tr}\otimes C$. Then $w(n+1)=K_0(n)w(n)$. By \eqref{inter} the entries of $K_0$ have a common denominator and numerators of degrees at most $C_0$. Indeed $L^{-1}$ has denominator $R$ and numerators of degree at most $e$, and $C$ has a presentation with denominator $W_*$. None of the denominators vanish at positive integers.

Fix one entry of the residual in \eqref{solve} and substitute $w(n+1)$. It becomes $r_0(n)w(n)$ with a rational row of numerator degree at most $d+C_0$ and the same denominator. Define
\[
 r_{i+1}(y)=r_i(y+1)K_0(y).
\]
Then $r_i(n)w(n)$ is that residual entry at $n+i$. The numerator degree of $r_i$ is bounded by $d+(i+1)C_0$, using the product of the shifted denominators. If $r_0$ is identically zero this entry needs no further argument. Otherwise let $m\le4$ be the first index at which $r_m$ is in the rational span of its predecessors. The semilinear recurrence shows inductively that every subsequent row belongs to their span. Some maximal minor of $r_0,\ldots,r_{m-1}$ is nonzero with numerator degree at most
\[
                  md+\tfrac12m(m+1)C_0\le4d+10C_0.
\]
At one positive integer $n\le4d+10C_0+1$ this minor is nonzero. All subsequent rows are regular there. After specialization they still belong to the span, since every larger minor was identically zero, or the first rows already span dimension four. By the assumed tests, $w(n)$ annihilates the first $m$ rows, since $n+m-1\le N$. It annihilates all of them. The residual entry vanishes on the entire tail and hence identically. Do this for each of the four entries and apply Theorem~\ref{syzygy}.
\end{proof}

For $E=3$ the bound gives $N+1=42p+35$. When the exact order is known, a normalized system has a unique solution as soon as the remaining columns have full rank, since consistency is guaranteed. If only an upper bound is known one can use the full sample bound and search from degree zero. A nonzero kernel on an arbitrary short sample alone is insufficient.

\subsection{A certifiable precision rule}
At the true degree normalize $U_{21}(0)=1$. Scale each equation by a known power of $p$ to make both the system matrix and right hand side integral. Pick any invertible square subsystem with determinant of valuation $\ell$. The cofactors are integral. If the solution is integral and the data are supplied modulo $p^{h+\ell}$, the solution is known modulo $p^h$. Indeed the perturbed matrix has the same determinant valuation for $h\ge1$, and its inverse applied to the residual of the true solution loses at most $\ell$ digits. Without integrality the bound $h+2\ell$ suffices since the solution has valuation at least $-\ell$. A minor can be certified by successively increasing input precision until a nonzero residue occurs. At degrees smaller than the true degree an injective system is certified in the same way.

For $(\zeta)$ the normalized denominator $\prod_{r=1}^p(1+py/r)^3$ is integral, as is $U=WL$. The identity $V=T(y+1)U(y)T(y)^{-1}$ and \cite[Theorem 2.1]{II} give integrality of $V$. The coefficient estimate
\[
 \vp([y^i]T)\ge B_p(i)=\min_{j\ge i}\big(j-\vp(j!)\big)
                        \ge (p-2)i/(p-1)
\]
means that a Taylor polynomial through degree $\lceil (h+\ell)(p-1)/(p-2)\rceil$ supplies every sample needed here modulo $p^{h+\ell}$. Thus the procedure can be implemented on the matrix Taylor coefficients. A degree bound is different from a bound on the valuations of the minors.

The recovered $U_{21}$ is a unit at zero. Formal division of $U$ by $U_{21}$ and multiplication by $(1+y)^e$ determine $Q,R$ to any required precision. In the sporadic table the integer coefficients have absolute value at most $192$. Reduction modulo $p^h>384$ determines each by its centered representative. A height or finite-list assumption is needed for this discrete identification from finite precision.

\subsection{An explicit formula using minors}
Let $B$ be any full-row-rank submatrix with $7(d+1)-1$ rows at $d=ep$ of the homogeneous sample system, with columns indexed starting at zero. Put $v_i=(-1)^i\det B_{\widehat i}$, where $B_{\widehat i}$ omits column $i$. Laplace expansion with a repeated row gives $Bv=0$. If $i(j)$ denotes the column of $[y^j]U_{21}$, the input polynomial for the next section is
\begin{equation}\label{minor}
                 W(y)=\frac{\sum_{j=0}^d v_{i(j)}y^j}{v_{i(0)}}.
\end{equation}
The denominator is nonzero by Theorem~\ref{syzygy}. This specifies the nonlinear operation on matrix values independently of any preferred elimination algorithm.

\section{The character projection of the recovered denominator}\label{projection}
We have recovered a polynomial from the translation law for the recurrence. Its zeros describe a full block of translated factors.
They carry no choice of a Dirichlet character. To make that choice
visible we sum the logarithm over translated blocks, separate the
residue classes and remove the linear ambiguity. The distinction
between the common denominator and the character will matter when
we return to the triangular row in Section~\ref{color}.

Take an odd prime $p$, a recovered order $e$ and $W$ from \eqref{minor}. Let $f>1$ be prime to $p$ and let $\theta$ be a nontrivial primitive character of conductor $f$ with values in the ring of integers $\OO$ of a finite extension of $\Qp$. We allow $p$ to divide the order of $\theta$. Write $\log_p$ for the logarithm vanishing on $p$ and roots of unity. Set
\[
 D(X)=\left(W(X)/(1+X)^e\right)^{1/e}
       =\prod_{r=1}^{p-1}(1+pX/r).
\]
The root with constant term one is unique in $\Qp[[X]]$, even if $p\mid e$. Define its discrete logarithmic primitive by
\begin{equation}\label{gdef}
 g(X)=\sum_{i\ge1}\frac{(-1)^{i-1}p^i}{i}
             \left(\sum_{r=1}^{p-1}r^{-i}\right)\sum_{a=0}^{X-1}a^i .
\end{equation}
The final sum is a polynomial, defined by its values on nonnegative integers. To see convergence, expand $a^i$ in falling factorials with integer coefficients. Summing a falling factorial of degree $k$ introduces the denominator $k+1$. Thus the $i$th summand has coefficient valuations at least $i-\vp(i)-\floor{\log_p(i+1)}$, tending to infinity. Formula \eqref{gdef} solves the difference equation in Theorem~\ref{main}. Its continuous solution with $g(0)=0$ is unique by density. The symmetry $D(-1-X)=D(X)$ gives $g(-X)=-g(X)$.

For each reduced representative $1\le a<f$, put $u_a=a/f$. Choose the unique $0\le s_a<p$ with $u_a+s_a\in p\Zp$, and put $t_a=(u_a+s_a)/p$. Define $\mathcal N F(X)=F(X)-F(0)-X(F(1)-F(0))$. Our projection is
\begin{equation}\label{projector}
{\displaystyle
 \mathcal H_\theta(X)=
 \sum_{(a,f)=1}\theta(a)\mathcal N
 \left[g(X+t_a)-\sum_{r=1}^{s_a}
               \log_p\left(1+\frac{pX}{pt_a-r}\right)\right].}
\end{equation}
The denominators in the finite correction are units. The shift alone would miss boundary terms.

\begin{lemma}\label{telescope}
For nonnegative integers $n$, with a star removing multiples of $p$,
\begin{equation}\label{H}
 \mathcal H_\theta(n)=\sum_{1\le x\le fpn}^{*}\theta(x)\log_p x
                   -n\sum_{1\le x\le fp}^{*}\theta(x)\log_p x .
\end{equation}
\end{lemma}
\begin{proof}
Define
\[
 \tau_a(X)=
 \frac{\prod_{0\le j<p,\ j\ne s_a}(pX+u_a+j)}
      {\prod_{j=1}^{p-1}(pX+j)} .
\]
In the numerator the offsets from $pt_a$ are $-s_a,\ldots,-1,1,\ldots,p-1-s_a$. In $D(X+t_a)$ the last $s_a$ positive offsets are $p-r$ with $1\le r\le s_a$. Replacing them by $-r$ gives
\[
 \tau_a(X)=\frac{D(X+t_a)}{D(X)}
      \prod_{r=1}^{s_a}\frac{p(X+t_a)-r}{p(X+1+t_a)-r}.
\]
The product for $0\le X<n$ telescopes. Taking its logarithm gives
\[
 g(n+t_a)-g(t_a)-g(n)
          -\sum_{r=1}^{s_a}\log_p(1+pn/(pt_a-r)).
\]
The common term $-g(n)$ cancels in the character sum. Alternatively, before telescoping, multiplying the progressions by $f$ produces the integers in \eqref{H} exactly once per reduced residue. The logarithms of the common denominator and of $f$ cancel. Applying $\mathcal N$ proves the equality.
\end{proof}

Thus for $j\ge2$ one has the explicit higher-coefficient operation
\begin{equation}\label{higher}
 [X^j]\mathcal H_\theta=
 \sum_{(a,f)=1}\theta(a)\left[
 \sum_{n\ge j}\binom nj t_a^{n-j}[X^n]g
       +\frac{(-p)^j}{j}\sum_{r=1}^{s_a}(pt_a-r)^{-j}\right].
\end{equation}
The positive sign before $(-p)^j$ follows from the minus sign on the logarithms in \eqref{projector}. The series converges in the coefficient norm. Changes of $g$ by a linear function have no effect.

\section{Normalization, all weights and a return algorithm}\label{weights}
We include the normalization argument from \cite{IV} to fix the Euler factor and the sign. For $q=p^h$ and a continuous function $\phi$ on $\Zp^\times$ define
\[
 I_h(\phi)=\theta(p)^h\sum_{a=1}^{f-1}\theta(a)
 \left(\sum_{1\le x<aq/f}^{*}\phi(x)
        -\frac af\sum_{1\le x<q}^{*}\phi(x)\right).
\]
These functionals have norm at most one on $\OO$-valued functions. If $\phi$ is constant on unit classes modulo $q$, write $pa=lf+a'$ with $1\le a'<f$. At level $h+1$ the extra $l$ complete sums cancel against the centering term. The remaining interval is the one indexed by $a'$ at level $h$. The permutation $a\mapsto a'$ and $\theta(a')=\theta(p)\theta(a)$ prove coherence. Uniform approximation therefore defines a bounded functional $I=\lim I_h$. The same argument applies to a reduction modulo $p^s$ factoring through level $h$. Reflection $x\mapsto q-x$ gives $I(\phi(-x))=-\theta(-1)I(\phi(x))$.

For $b\ge1$ with $\theta(-1)=(-1)^{1-b}$ set
\begin{equation}\label{G}
 u(x)=\frac{\log_p(x^{p-1})}{\log_p(1+p)},\quad
 \G_b(T)=\sum_{i\ge0}I\left(x^{-b}\binom{u(x)}i\right)T^i,\quad
 M_j=I(x^{-j}).
\end{equation}
The series has integral coefficients by the binomial theorem on $\Zp$.
\begin{theorem}\label{interpolate}
One has
\begin{align}
 \G_b((1+p)^z-1)&=(-f)^b(f^{p-1})^{-z}
       L_p(b-(p-1)z,\theta\wt^{1-b}), \qquad z\in\Zp,\label{kl}\\
 \mathcal H_\theta(X)&=\sum_{j\ge2}\frac{p^j}{j}M_j(X^j-X),\label{exp}\\
 M_j&=(-f)^j L_p(j,\theta\wt^{1-j})
           \quad\text{if }\theta(-1)=(-1)^{1-j}.\label{mon}
\end{align}
The other $M_j$ vanish. The tail of \eqref{exp} from degree $J\ge2$, including its linear terms, has valuation at least $J-\floor{\log_p J}$.
\end{theorem}
\begin{proof}
Use $B_1(X)=X-1/2$ and $B_{k,\theta}=f^{k-1}\sum_a\theta(a)B_k(a/f)$. For positive integers $z$ with $k=1-b+(p-1)z>1$ the binomial integrand is $x^{k-1}$. Before removing multiples of $p$, the partial sum in $I_h$ is
\[
 \frac{B_k(1+aq/f-r_a/f)-B_k(1)}{k},
\]
where $r_a$ represents $aq\bmod f$ in $[1,f-1]$. The constant term $B_k(1)$ cancels, and the complete power sum tends to zero as $q\to0$ $p$-adically. For fixed $k$ the terms containing positive powers of $q$ vanish uniformly. Reflection and $\theta(p)^h\theta(a)=\theta(r_a)$ leave $\theta(-1) f^{1-k}B_{k,\theta}/k$. Removing multiples of $p$ subtracts $\theta(p)p^{k-1}$ times the preceding level. In the convention
\[
 L_p(1-k,\theta\wt^{1-b})=-(1-\theta(p)p^{k-1})B_{k,\theta}/k
\]
this is \eqref{kl}. The given integers $z$ are dense, and the nontrivial tame part excludes a pole. Continuity proves \eqref{kl} and evaluation at zero proves \eqref{mon}. The wrong parity vanishes by reflection.

For the second assertion let $N=(p-1)p^l\to0$ $p$-adically. At each positive integer argument in \eqref{H} replace $\log_p x$ by the limit of $(x^N-1)/N$. Use
\[
 \sum_{x=1}^{fm}\theta(x)x^N=
 \sum_{j=1}^{N+1}\binom{N}{j-1}\frac{B_{N+1-j,\theta}}{j}(fm)^j,
\]
obtained by summing each arithmetic progression with Bernoulli polynomials. Evaluate at $m=pn$ and subtract $\theta(p)p^N$ times the value at $m=n$. The constant subtractions disappear by the character sum, the degree-one term by $\mathcal N$, and the term $N+1$ by $B_{0,\theta}=0$. For $2\le j\le N$ the coefficient of $n^j-n$ after division by $N$ is, with $s=N+1-j$,
\[
 \frac{(fp)^j}{j}\binom{N-1}{j-1}
             (1-\theta(p)p^{s-1})\frac{B_{s,\theta}}s.
\]
The quotient $B_{s,\theta}/s$ is integral. Indeed
$\sum_{a=1}^f\theta(a)(1+T)^a/((1+T)^f-1)$ belongs to $\OO[[T]]$ after canceling $T$. Substitution of $T=\exp Z-1$ yields the stated quotients in the basis $Z^{s-1}/(s-1)!$, since powers of $\exp Z-1$ have integral divided-power coefficients. The terms have valuation at least $j-\vp(j)$ uniformly in $l$. For fixed $j$ use $\binom{N-1}{j-1}\to(-1)^{j-1}$ and interpolation at $1-s=j-N$ to obtain $p^j M_j/j$. The uniform bound justifies the limit and the tail estimate. Equality on nonnegative integers identifies the restricted series.
\end{proof}

\subsection{Extracting a finite jet}
For $i\ge0$ put $k_i=b+(p-1)i$ and $t_i=(1+p)^{-i}-1$. Equation \eqref{G} gives $\G_b(t_i)=M_{k_i}$. For $b=1$ one may start at $i=1$, avoiding the canceled linear coefficient of \eqref{exp}. The substitution to the conventional Iwasawa variable is $(1+p)^b(1+T)^{-(p-1)}-1$, an invertible formal substitution for the $(p,T)$-adic topology. The conductor twist in \eqref{kl} is a unit. Thus a nonzero reduction has the same order in either coordinate.

\begin{proposition}\label{return}
Let $r,h\ge1$, $m=r+h-1$, and choose $m$ consecutive indices starting at $0$ for $b\ge2$ or at $1$ for $b=1$. Put $B=h+m-1+\vp((m-1)!)$ and let $K$ be the largest $k_i$ used. The coefficients of $\mathcal H_\theta$ through degree $K$ at precision $B+K$ determine $\G_b\bmod(p^h,T^r)$.
\end{proposition}
\begin{proof}
Division by $p^{k_i}/k_i$ gives the moments to precision $B$. The monic polynomial $P(T)$ of the nodes has all coefficients below degree $r$ divisible by $p^{m-r+1}=p^h$, since every node is in $p\Zp$. For an integral series, division by $T-t$ with $t\in p\Zp$ leaves an integral quotient after subtracting its value at $t$. Its degree-$j$ coefficient is $\sum_{n>j}c_nt^{n-1-j}$. Iterating gives the interpolation polynomial plus $P$ times an integral series. The error vanishes in our quotient. Since $\vp(t_i-t_j)=1+\vp(i-j)$ for distinct indices, the Lagrange denominators have valuation at most $m-1+\vp((m-1)!)$. This proves the claim. The sharper coefficient-specific precision threshold is given in \cite[Theorem 7.1]{IV}.
\end{proof}

To make the return effective in \eqref{higher}, a truncation of \eqref{gdef} is sufficient whenever every omitted $i$ satisfies $i-2\floor{\log_p(i+1)}\ge B+K$. Substitution of $X+t_a$ is integral and bounded in the Gauss norm. Beyond $i\ge4$, the inequality $2\log_p(i+1)\le i/2$ holds for $p\ge5$ (at $i=4$ equality holds for five). Thus keeping terms through $2(B+K)+4$ suffices in the application. Exact polynomial arithmetic before reduction avoids extra division losses.

\section{Which character is distinguished?}\label{color}
For the twelve homogeneous rows we have $R(y)=cy^e$ and
$Q(y)=(2y+1)^{e-2}(a y(y+1)+b_0)$. The data used in this section are those of \cite[Sections 2, 4--7]{I}. All entries in the following table are recovered by division as in Theorem~\ref{syzygy} if the transfer is given. The table records the arithmetic identifications known to us. A blank weight column means that no same-row identification is asserted here.
\begin{center}\small
\begin{tabular}{@{}lrrrrll@{}}\toprule
Row & $e$ & $a$ & $b_0$ & $c$ & Character used & Weight\\\midrule
A&2&7&2&$-8$&&\\
B&2&9&3&27&$\chi_{-3}$&2\\
C&2&10&3&9&$\chi_{-3}$&2\\
D&2&11&3&$-1$&&\\
E&2&12&4&32&$\chi_{-4}$&2\\
F&2&17&6&72&$\chi_{-3}$&2\\
$(\gamma)$&3&17&5&1&&\\
$(\alpha)$&3&10&4&64&&\\
$(\delta)$&3&7&3&81&&\\
$(\varepsilon)$&3&12&4&16&&\\
$(\eta)$&3&11&5&125&$\chi_5$&3\\
$(\zeta)$&3&9&3&$-27$&$\chi_{-3}$&4\\\bottomrule
\end{tabular}
\end{center}
For $p\ge5$ the homogeneous hypotheses hold for each of these rows except $(\eta)$ at $5$, where \cite[Section 9]{I} gives an obstruction to the assumed analytic transfer. We exclude this pair from the recovery claim. The rational pole identity still makes sense given the recurrence at this pair.

\begin{corollary}\label{six}
For $(\zeta)$ and $(\eta)$ the square class of $c$ gives the character in the table. For all six indicated rows, under the prior restriction to quadratic characters of conductor at most five, the character can also be identified from the recovered recurrence by testing $A(6)\bmod7$ and $A(10)\bmod11$. The reconstructed logarithm satisfies
\begin{align*}
 \alpha_A &=\frac{u_A\theta(p)}2 M_2
       &&(A=\mathrm B,\mathrm C,\mathrm E,\mathrm F),\\
 K_p&=-\frac{\chi_5(p)}2 M_3
       &&((\eta),\ p\ge7),\\
 \delta_p&=\frac{\chi_{-3}(p)}6 M_4
       &&((\zeta),\ p\ge5).
\end{align*}
Here $\alpha_A,K_p,\delta_p$ denote the first specified off-diagonal transfer constants in \cite[Section 4]{IV}, and $u_A$ in table order is $3,1,2,10$.
\end{corollary}
\begin{proof}
The square classes of $-27$ and $125$ are represented by $-3$ and $5$, respectively. The two auxiliary tests are finite recurrence computations with $A(0)=1,A(1)=b_0$. They give $(+,-)$ for B, C, F and $(\zeta)$, $(-,-)$ for E, and $(-,+)$ for $(\eta)$, where each sign is the corresponding unit residue. These are the values of the listed characters at $7,11$. The trivial character gives $(+,+)$. There are no other primitive quadratic possibilities in the given range. Substitution of \eqref{mon} into the earlier arithmetic inputs
\[
 \alpha_A=\frac{u_A\theta(p)f^2}{2}L_p(2,\theta\wt^{-1}),\quad
 K_p=\frac{125\chi_5(p)}2L_p(3,\chi_5\wt^{-2}),\quad
 \delta_p=\frac{27\chi}{2}L_p(4,\psi\wt^{-3})
\]
gives all three statements. In particular $M_4=6\chi\delta_p$ and \eqref{master} follows from Theorem~\ref{interpolate}. This proves the reconstruction assertions in Theorem~\ref{main}.
\end{proof}

The square-class rule is specific to the two indicated cubic rows. It would give a trivial class for C. The sign tests identify a character in a specified finite set and alone cannot determine an unrestricted conductor. For every admissible row one may apply \eqref{projector} to \emph{any} external tame character. Only an additional arithmetic identity such as \eqref{old} distinguishes a particular weight of that same matrix.

\section{A direct scalar construction in the three Cooper rows}\label{cooper}
The determinant of a product is independent of the order of its factors. This is
useful only if their scalar product still contains the nonlinear
part of the logarithm. In the triangular case that logarithm is
linear. The extra factors in the balanced Cooper steps survive
taking determinants, so in these rows we can bypass the
reconstruction of the full step.

The three remaining rows have $e=3$ and $R(x)=d x(1-\kappa^2 x^2)$ with $c=-d\kappa^2$. The input from \cite[Theorem 8.1]{I} is the transfer in a balanced basis. Use $f_0(x)=1-\kappa x$,
\[
 E(x)=\diag(1,f_0(x)/x),\qquad K(x)=E(x+1)L(x)E(x)^{-1}.
\]
The parameter table is
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}\toprule
Row&$a$&$b_0$&$c$&$d$&$\kappa$\\\midrule
$s_7$&13&4&$-27$&3&3\\
$s_{10}$&6&2&$-64$&4&4\\
$s_{18}$&14&6&192&$-12$&4\\\bottomrule
\end{tabular}
\end{center}
Write $T$ for the balanced matrix in this section, $\Delta=\det T$ and $\ell(X)=\log_p(\Delta(X)/\Delta(0))$. We use the arithmetic input
\[
 T(X+1)K(X)=K(pX+p-1)\cdots K(pX)T(X),
 \qquad\Delta\in\Qp\langle X\rangle^\times .
\]
The last hypothesis implies $\Delta(X)/\Delta(0)\in1+p\Zp\langle X\rangle$, by the unit criterion in one variable. In particular $\ell$ is restricted analytic. For $a=1,\kappa-1$ use $\tau_a$ of Lemma~\ref{telescope} with $f=\kappa$.

\begin{theorem}[Determinant extraction]\label{det}
For all three balanced matrices,
\begin{align}
 \frac{\Delta(X+1)}{\Delta(X)}
      &=c^{p-1}\tau_1(X)\tau_{\kappa-1}(X),\label{ratio}\\
 [X^j]\ell(X)&=\big(\kappa^j-(\kappa/l)^j-2\big)[X^j]g(X)
                      \qquad(j\ge2),\label{ell}
\end{align}
where $l=3$ for $\kappa=3$ and $l=2$ for $\kappa=4$. Define
\[
 g_\Delta(X)=\sum_{\substack{n\ge3\\ n\ {\rm odd}}}
       \frac{[X^n]\ell(X)}{\kappa^n-(\kappa/l)^n-2}X^n .
\]
Then $g_\Delta$ is restricted analytic and may replace $g$ in \eqref{projector}. In particular for the character $\theta=\chi_{-3}$ or $\chi_{-4}$, respectively, all even moments are given by
\begin{equation}\label{cooperformula}
\begin{split}
 \kappa^j L_p(j,\theta\wt^{1-j})={}&
 \frac{j}{p^j}\sum_{a=1,\kappa-1}\theta(a)
 \left(\sum_{\substack{n>j\\ n\ {\rm odd}}}
 \frac{\binom nj t_a^{n-j}[X^n]\ell}{\kappa^n-(\kappa/l)^n-2}\right.\\
 &\hspace{45mm}\left.+
 \frac{p^j}{j}\sum_{r=1}^{s_a}(pt_a-r)^{-j}\right).
\end{split}
\end{equation}
The sum over $a$ has the two indicated terms.
\end{theorem}
\begin{proof}
One has
\[
 \det K(x)=c\,\frac{x^2(x+1/\kappa)(x+1-1/\kappa)}{(x+1)^4}.
\]
Take the product over $x=pX+j$ for $0\le j<p$ and divide by $\det K(X)$. The part $x^2/(x+1)^2$ telescopes. From each of the remaining two numerator progressions remove the term $p(X+t_a)$. The permutation of reduced classes induced by $p^{-1}$ modulo $\kappa$ gives $\{t_1,t_{\kappa-1}\}=\{1/\kappa,1-1/\kappa\}$. Thus those two factors cancel the two remaining small-step factors together with the denominator endpoint $p^2(X+1)^2$. This proves \eqref{ratio}.

Let $V(n)=\sum_{1\le u\le pn}^{*}\log_p u$. Then $g(n)=V(n)-nV(1)$ by \eqref{gdef}. Summing logarithms of \eqref{ratio} for $X=0,\ldots,n-1$ gives a linear term and two progression sums. Their numerators cover the units prime to $\kappa$ up to $\kappa pn$. Removing the multiples of $l$ gives $V(\kappa n)-V((\kappa/l)n)$ up to a linear term. Both denominators contribute $-V(n)$. After applying $\mathcal N$ and using density this yields
\[
 \mathcal N\ell(X)=\mathcal N\big(g(\kappa X)-g((\kappa/l)X)-2g(X)\big).
\]
Hence \eqref{ell}. The multipliers are $3^n-3$ and $(2^n-2)(2^n+1)$, respectively, nonzero for $n\ge2$. Since $g$ is odd, $g_\Delta=g-[X]g\cdot X$. This proves convergence even if a multiplier is a nonunit. Substitution into \eqref{higher} and \eqref{mon} gives \eqref{cooperformula}.
\end{proof}

\begin{corollary}[Comparison of two different rows]\label{cross}
With $\ell$ taken solely from $s_7$, construct $g_\Delta$ as above and apply \eqref{projector} for $f=3$. Then
\[
 {\qquad \delta_p^{(\zeta)}=
          \frac{2\chi}{3p^4}[X^4]\mathcal H_{\psi}(g_\Delta).\qquad}
\]
The same construction gives the whole branch in \eqref{master}. For $s_{10},s_{18}$ it gives the branch of the quadratic constant of E. These equalities compare intrinsic determinant data in one row with an identified arithmetic constant of another.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{det} and Corollary~\ref{six} at $j=4$ or $2$ as appropriate. The signs in the sum in \eqref{cooperformula} are $+1,-1$. The original determinant product has both signs positive in its logarithm. Dividing the coefficients by the indicated nonzero multipliers before translation is necessary for this derivation.
\end{proof}

\subsection{Finite precision and recovery of the conductor}
For fixed $j$ and $h$, take $D_0\ge2(h+j+2)+4$. All coefficients of $g$ above $D_0$ have valuation at least $h+j$ by \eqref{gdef}, since a power sum of index $i$ has degree $i+1$. It suffices to know $[X^n]\ell$ for odd $3\le n\le D_0$ to precision
\[
 h+j+\vp\big(\kappa^n-(\kappa/l)^n-2\big).
\]
Division and \eqref{higher} then give the moment to precision $h$. Precision in the unit series $\Delta/\Delta(0)$ is preserved by the logarithm, since a multiplicative error in $1+p^s\Zp\langle X\rangle$ for $s\ge1$ has logarithm in $p^s\Zp\langle X\rangle$.

Even if $\kappa$ is unspecified within the three-row class, the rational function in \eqref{ratio} determines it. Put $t=pX$, $N=2p-2$ and
\[
 P(t)=\prod_{j=1}^{p-1}(t+j)^2\frac{\Delta(1+t/p)}{\Delta(t/p)} .
\]
This is a degree-$N$ polynomial of leading coefficient $c^{p-1}$. Its roots are exactly $-a/\kappa-j$ with the unique $p$-nonunit omitted from each progression. Their reduced rational denominators recover $\kappa$. The $N+1$ nodes $t=pi$, $0\le i\le N$, suffice. Lagrange interpolation loses at most $N+\vp(N!)=2p-1$ digits.

For a finite-precision test of the conductor, evaluate at the candidate roots of each of the two types. Within each true progression the allowed roots cover the nonzero residues modulo $p$ exactly once. Two true roots of the same residue have difference of valuation exactly one, since the numerator over $\kappa$ is nonzero and has absolute value less than $\kappa p<p^2$. A false candidate has at most two congruent true roots modulo $p$. Each difference has valuation at most two, by clearing $12$ and using $12p<p^3$. At most one has valuation greater than one. Thus $P$ at a false candidate has valuation at most three. Knowing $\Delta(i)/\Delta(0)$ for $0\le i\le2p-1$ modulo $p^{2p+3}$ suffices. Once $\kappa$ is known, $\widehat T(X)=E(pX)^{-1}T(X)E(X)$ satisfies \eqref{inter} meromorphically and has invertible positive integer values. The extra roots $\pm1/\kappa$ of $R$ miss the orbit in \eqref{rcond}. This gives a second route via Theorem~\ref{syzygy}.

\section{An infinite family of higher coefficients of the triangular transfer}
\label{pole:sec}
We now return to the second question of the introduction. The
logarithm used earlier reorganized the data before taking Taylor
coefficients. In the original entry the factorial denominators
remain. To detect them one needs a sequence of degrees in the
class of four along which the numerator does not cancel the
factorial. Degrees with a large power of $p$ and a small fixed
offset make the relevant residues accessible.

Fix $p\ge5$. Write $Y_0=1$, $Y_1=3$ and
\[
 (n+1)^3Y_{n+1}=(2n+1)(9n(n+1)+3)Y_n+27n^3Y_{n-1}.
\]
Use the actual two-dimensional analytic transfer of \cite[Theorem 2.1]{II}, in the convention
\[
 T(n)\binom{Y_n}{Y_{n-1}}=\binom{Y_{pn}}{Y_{pn-1}},\qquad
 e_1^{\mathsf t}T(z/p)=(A(z),B(z))=\sum_{m\ge0}(A_m,B_m)z^m .
\]
Here $A(z),B(z)$ abbreviate the two normalized series from \eqref{row}. In particular $A_0=1$, $B_0=0$, the first two positive degrees vanish, $(A_3,B_3)=(a_p,0)$ and $(A_4,B_4)=(0,\delta_p)$ by \cite{II}. Our aim is to compute the leading factorial residues of infinitely many higher coefficients.

Use the unramified quadratic algebra
\[
 \mathcal O=\mathbb Z_p[s]/(s^2-3),\qquad
 \rho=9+6s,\qquad t=\rho^{-1},\qquad \mathfrak r_m=A_m+tB_m .
\]
This notation retains both components when the algebra splits. We have $\rho=18+27t$, $27t^2+18t=1$, and $s=(3+9t)/2$. Write $\eta=(3/p)$, and let $\varphi$ be the lift of Frobenius, given by $\varphi(s)=\eta s$. Put
\[
 C=-\frac{\rho^p/\varphi(\rho)-1}{p}\pmod p,\qquad
 L_0(d)=d-v_p(d!).
\]
Here $C$ is a residue in the quadratic algebra, distinct from the rational matrix of \eqref{inter}, and $a_p=\alpha$ in \eqref{old}. Its meaning will become explicit in Section~\ref{pole:real}.

\begin{theorem}\label{pole:law}
Suppose $m=rp+j$ with $r\ge1$ and $0\le j\le p-2$. Assume
\begin{equation}\label{pole:strict}
 L_0(d)>L_0(m)\qquad(d>m).
\end{equation}
Then $p^r r!\mathfrak r_m$ is integral and
\begin{equation}\label{pole:formula}
 {\quad p^r r!\mathfrak r_{rp+j}\equiv C^r\mathfrak r_j\pmod p .\quad}
\end{equation}
In particular \eqref{pole:strict} holds whenever the base-$p$ digit sum $s_p(m)$ is at most $2p-4$ under the stated restriction on $j$.
\end{theorem}

\subsection{The precise projection input}
We use the two critical-point evaluations in \cite[Section 2]{II}. We spell out the properties of this input to isolate the dependence on the construction of the triangular transfer. The first-row coefficients in the variable $y$ are $p^m(A_m,B_m)$. For a contributing homogeneous degree $d$ the input is $p^d[t_0^d]S(t_0,\mathbf X)$, where $t_0=py$, $\mathbf X=(u,v)$ and
\[
 S=\exp(G)U,\qquad
 G=\sum_{i=1}^8 e_i\widetilde g(t_0\lambda_i),\qquad
 \widetilde g(w)=g(w/p)-g'(0)w/p.
\]
Here $U$ is integral in the local variables with $U(0,\mathbf X)=1$,
\begin{align*}
 (\lambda_i)&=(1,1+v-u,u,v,1-u,1-v,1-u-v,v-u),\\
 (e_i)&=(2,1,-2,-2,-1,-1,-1,-1).
\end{align*}
The forms are units at the two regular points $v=\pm s/3$, $u=(1-v)/2$. They satisfy $\sum e_i\lambda_i=0$. Writing $\lambda_i=a_i+b_{i1}u+b_{i2}v$, the selected point $v=s/3$ gives
\[
 \prod_i\lambda_i^{e_i a_i}=\rho,\qquad
 \prod_i\lambda_i^{e_i b_{ij}}=1\quad(j=1,2).
\]
The other point gives the conjugates. All products in this display are evaluated at the point. The logarithm of a factorial block is
\[
 g(y)=\sum_{k\ge1}\frac{(-1)^{k-1}p^k H_k}{k}
       \sum_{a=0}^{y-1}a^k,\qquad H_k=\sum_{u=1}^{p-1}u^{-k}.
\]
The inner sum is taken as its power-sum polynomial. This is an odd restricted series, by the invariance of $g(y+1)-g(y)$ under $y\mapsto-1-y$.

In the two local projections the degree $d$ input has valuation at least $L_0(d)$. Both the projection and the inverse of the reconstruction matrix have integral power series in $\tau=1/y$. Thus only $d\ge m$ can contribute in degree $m$ in $y$, and under \eqref{pole:strict} all $d>m$ disappear after scaling by $m!p^{-m}$ and reducing modulo $p$. At $\tau=0$ the projection is evaluation and the row of the reconstruction matrix is $(1,1/\rho)$. We conclude, at the selected point $x$, that
\begin{equation}\label{pole:leading}
 m!\mathfrak r_m\equiv m![t_0^m]S(t_0,x)\pmod p .
\end{equation}
The two sides are integral. The statement also applies to each $0\le j\le p-2$, since $L_0(d)\ge p-1$ for $d\ge p-1$. This use of local projection is the transfer-specific input to the factorial calculation. The function $g$ here is exactly the one recovered from the denominator in \eqref{gdef}.

\subsection{Losses in the local logarithm}
Write $G_d=[t_0^d]G(t_0,x)$ and $D_d=\sum_i e_i\lambda_i(x)^d$. For odd $d\ge3$ the power-sum formula gives, with $\mathcal B_1=-1/2$,
\[
 G_d=\frac{D_d}{d(d-1)}
       \sum_{k\ge d-1}(-1)^{k-1}p^{k-d} H_k
                         \binom{k-1}{d-2}\mathcal B_{k+1-d}.
\]
The terms $k\ge d$ inside the sum are integral since $\mathcal B_1$ is integral and $v_p(\mathcal B_l)\ge-1$ for $l\ge2$. The term with $k=d-1$ is $-H_{d-1}/p$, integral whenever $p-1\nmid d-1$. Thus
\begin{equation}\label{pole:g}
 v_p(G_d)\ge-v_p(d(d-1))-\mathbf1_{p-1\mid d-1}+v_p(D_d).
\end{equation}
The valuation in the split case is the minimum over both components. In degree $p$ we have $D_p\in p\mathcal O$ by balance. Since $H_{p-1}\equiv-1\bmod p$, it follows that
\[
 pG_p\equiv-D_p/p\pmod p.
\]
For any unit $w$ put $q_\varphi(w)=(w^p/\varphi(w)-1)/p\bmod p$. This is additive on products. Balance gives
\begin{align*}
 D_p/p
 &\equiv\sum_i e_i\varphi(\lambda_i(x)) q_\varphi(\lambda_i(x))\\
 &\equiv q_\varphi(\rho)+\varphi(u)q_\varphi(1)+\varphi(v)q_\varphi(1)
 \equiv q_\varphi(\rho)\pmod p.
\end{align*}
In particular $pG_p\equiv C\bmod p$.

All $d!G_d$ are integral. Among $d\ge p$ only $d=p$ and $d=2p-1$ can have nonzero reduction. Indeed for $p<d<2p-1$ the odd degrees have $p\nmid d(d-1)$ and $p-1\nmid d-1$. At $d=2p-1$ the possible loss is one. For $2p\le d<p^2$ the bound \eqref{pole:g} allows a loss of at most one unless $p\mid d(d-1)$ and $p-1\mid d-1$. The only such $d$ in this interval is $p(p-1)+1$, where $v_p(d!)\ge p-1>2$. For $p^l\le d<p^{l+1}$ with $l\ge2$ we use $v_p(d!)\ge p^{l-1}>l+1$. These inequalities prove the assertion.

\begin{proof}[Proof of Theorem~\ref{pole:law}]
In $m![t_0^m]S$ a summand with $h+\sum_d d n_d=m$ has the form
\[
 \frac{m!}{h!\prod_d(d!)^{n_d}n_d!}
       (h!U_h)\prod_d(d!G_d)^{n_d},
 \qquad U_h=[t_0^h]U(t_0,x).
\]
The prefactor is an integer counting partitions with $h$ distinguished unused elements. It factors into the multinomial coefficient for the sizes $h,d n_d$ and the partition counts $(d n_d)!/((d!)^{n_d} n_d!)$. A surviving term has $h<p$. The contribution from $d<p$ with $n_d>0$ requires $d n_d<p$. In fact, if $n_d<p\le d n_d$ then the partition count has a factor of $p$. If $n_d\ge p$, then $v_p((d n_d)!)>v_p(n_d!)$ as $d\ge3$. For $d=2p-1$ and $n=n_d\ge2$, the interval from $n+1$ to $(2p-1)n$ contains more than $n$ multiples of $p$ counted with valuation. More precisely, writing $b=\lfloor (p-1)n/p\rfloor\ge1$ gives
\[
 v_p(((2p-1)n)!)=n+b+v_p((n+b)!)\ge n+1+v_p(n!).
\]
Thus its partition count vanishes modulo $p$. With $n=1$ this degree has units digit $p-1$, impossible for a surviving multinomial since $j\le p-2$.

Indeed, by the factorial valuation formula the multinomial coefficient is prime to $p$ exactly when there are no carries in the addition of its arguments in base $p$. Consequently the sum of $h$ and all the surviving $d n_d$ with $d<p$ is $j$, and $n_p=r$. The only remaining terms give
\[
 m![t_0^m]S\equiv\frac{m!}{p^r r!}(pG_p)^r[t_0^j]S\pmod p .
\]
As $v_p(m!)=r+v_p(r!)$, the first factor is a unit. Using \eqref{pole:leading} in both degrees proves \eqref{pole:formula}. Finally $L_0(m+1)=L_0(m)+1$ because $j\ne p-1$. For $d\ge m+2$ we have
\[
 (p-1)(L_0(d)-L_0(m))=(p-2)(d-m)+s_p(d)-s_p(m)
 \ge 2(p-2)+1-s_p(m).
\]
This proves the digit-sum criterion.
\end{proof}

\section{The real quadratic character and the obstruction}\label{pole:real}
Write $\vartheta=\chi_{12}$ for the even quadratic character with positive classes $1,11$ and negative classes $5,7$. Its value at $p$ is $\eta$. The next proposition identifies the arithmetic content of the leading residue.

\begin{proposition}\label{pole:quadratic}
In $\mathcal O$ put $\epsilon=2+s$. Then
\[
 L_p(1,\vartheta)=\frac{1-\eta/p}{s}\log_p\epsilon.
\]
The coefficient of $t$ in $C$ is $-9L_p(1,\vartheta)/2\bmod p$.
\end{proposition}
\begin{proof}
The logarithmic evaluation is the classical quadratic case of the $p$-adic class number formula. We give the character-sum normalization explicitly to identify its precise factor inside the factorial residues. Let $q=p^h$, $f=12$ and
\[
 I_h=\eta^h\sum_{a=1}^{f-1}\vartheta(a)
                   \sum_{1\le x<aq/f}^{*} x^{-1},
\]
where the star omits multiples of $p$. The centering term is zero since $\sum a\vartheta(a)=0$. Then $I_h\equiv-f L_p(1,\vartheta)\bmod p^h$. For clarity, this follows directly from interpolation. For fixed even $k>1$ divisible by $p-1$ replace $x^{-1}$ by $x^{k-1}$. At level $l$ before omitting multiples of $p$ the partial power sum is
\[
 \frac{\mathcal B_k(1+ap^l/f-r_a/f)-\mathcal B_k(1)}{k},
\]
with $r_a$ the least positive residue of $ap^l\bmod f$. Reflection of the Bernoulli polynomials and the permutation of the residues give the weighted limit $f^{1-k}\mathcal B_{k,\vartheta}/k$. Here we use the convention $\mathcal B_{k,\vartheta}=f^{k-1}\sum_a\vartheta(a)\mathcal B_k(a/f)$. Restoring the star multiplies by $1-\eta p^{k-1}$. By interpolation this is $-f^{1-k}L_p(1-k,\vartheta)$. For any integral test function depending modulo $p^h$ only on its argument modulo $p^h$, all levels $l\ge h$ agree modulo $p^h$. Indeed in passing from $l$ to $l+1$ write $pa=bf+a'$. The $b$ full blocks cancel the change of the centering term $a/f$ times the full sum, and the remaining interval corresponds to $a'$ with $\eta\vartheta(a)=\vartheta(a')$. Now take $k=(p-1)p^n$, $n\to\infty$. Uniformly on units $x^{k-1}\to x^{-1}$ and $f^{-k}\to1$. This proves the congruence for $I_h$.

Choose a primitive twelfth root $\zeta$ in an unramified extension with $\zeta+\zeta^{-1}=s$, working componentwise in the split case. Define
\[
 \ell(X)=p^{-1}\log\frac{1-X^p}{(1-X)^p}.
\]
For a nontrivial twelfth root $X$ we have
\begin{equation}\label{pole:log}
 \ell(X)\equiv\frac{\sum_{1\le j<q}^{*}X^j/j}{1-X^q}\pmod{p^h}.
\end{equation}
Indeed the logarithm divided by $p$ is integral and converges in the $p$-adic completion of $\mathbb Z_p[X,(1-X)^{-1}]$, since the ratio is $1$ modulo $p$. Its expansion at zero is $\sum_{p\nmid j,\ j>0}X^j/j$, whose coefficients are periodic modulo $p^h$ with period $q$. After clearing the denominators of the finite reductions modulo $p^h$ this is a polynomial identity. Evaluation is valid since the denominators are units.

The Gauss sum is $\tau=\sum_a\vartheta(a)\zeta^a=2s$. Direct substitution gives $\sum_a\vartheta(a)\zeta^{ab}=\tau\vartheta(b)$ also for nonunits $b$. Use $1/(1-y)=-f^{-1}\sum_{k=0}^{f-1} k y^k$ for $y^f=1$, $y\ne1$. Then \eqref{pole:log} gives
\[
 \sum_a\vartheta(a)\ell(\zeta^a)
 \equiv-\frac{\tau}{f}\sum_{1\le j<q}^{*}\frac1j
                    \sum_{k=0}^{f-1} k\vartheta(j+qk)\pmod{p^h}.
\]
Take $j=fx-bq$, $b=\lfloor fx/q\rfloor$, as $x$ runs over the units between $1$ and $q-1$. Now $\vartheta(j+qk)=\eta^h\vartheta(k-b)$, and
\[
 \sum_{k=0}^{f-1}k\vartheta(k-b)=-f\sum_{r=1}^b\vartheta(r)
                                 =f\sum_{r>b}^{f-1}\vartheta(r).
\]
The first equality follows by shifting the summation, using evenness and the vanishing first moment. Replacing $j^{-1}$ by $(fx)^{-1}$ modulo $p^h$ yields $-\tau I_h/f$. Taking the limit gives $\tau L_p(1,\vartheta)$. On the other hand
\[
 \prod_{\vartheta(a)\ne0}(1-\zeta^a)^{\vartheta(a)}
    =\frac{2-s}{2+s}=\epsilon^{-2}.
\]
The weighted logarithm is therefore $2(1-\eta/p)\log_p\epsilon$, proving the identity.

Finally $\rho=3s\epsilon$, $\varphi(\epsilon)=\epsilon^\eta$. The quotient $(3s)^p/\varphi(3s)$ is a rational unit, so it contributes only a scalar. Modulo $p$ we have
\[
 q_\varphi(\epsilon)
 \equiv p^{-1}\log_p(\epsilon^{p-\eta})=sL_p(1,\vartheta).
\]
Using $s=(3+9t)/2$ and the negative sign in $C$ proves the coefficient claim.
\end{proof}

\begin{corollary}\label{pole:infinite}
For $a\ge1$ put $m=p^a+3$, $r=p^{a-1}$. We have
\[
 {\quad p^r r! B_{p^a}
 \equiv-\frac92\,\eta^{a-1} L_p(1,\chi_{12})\pmod p,\quad}
\]
and on the original weight class of four we obtain
\[
 {\quad p^r r! B_m
 \equiv-\frac92\,\eta^{a-1}a_p L_p(1,\chi_{12})\pmod p.\quad}
\]
At $p=5$ the exact valuation is
\[
 v_5(B_{5^a})=v_5(B_{5^a+3})=-\frac{5^a-1}{4}\qquad(a\ge1).
\]
Thus the second entries in the single class $m\equiv4\bmod4$ at $p=5$ cannot be the moments of any bounded measure on $\mathbb Z_5^\times$. No fixed nonzero rational function of $m$ multiplying those entries can restore boundedness. Even $m!B_m$ fails continuity in the arithmetic weight variable.
\end{corollary}
\begin{proof}
The digit sums are one and four, respectively, and $\mathfrak r_0=1$, $\mathfrak r_3=a_p$ are scalar. In \eqref{pole:formula} raising $C$ to the $p^{a-1}$-st power applies $\varphi^{a-1}$ on reduction, multiplying the $t$-coordinate by $\eta^{a-1}$. Apply Proposition~\ref{pole:quadratic}. At five $a_p\equiv4$ by the frame calculation below and $L_5(1,\chi_{12})\equiv1$ by $I_1$. Hence $5^r r! B_m$ is $2$ modulo five for odd $a$ and $3$ for even $a$. The same scaling on $B_{5^a}$ also gives a unit. Its valuation as a scaling factor is $r+v_5(r!)=(5^a-1)/4$. This proves \eqref{infinite} and finishes Theorem~\ref{main}. A bounded measure integrates the norm-one functions $x^{-m}$ with a uniform bound. The valuation of any nonzero rational function of $m=3+5^a$ is $O(a)$ by extraction of its order at three, so it does not remove the obstruction. Finally $m!/(5^r r!)\equiv(-1)^r3!\bmod5$ by Wilson's theorem, a fixed nonzero residue. Thus the two alternating residues remain different although $m\to3$ in $\mathbb Z_5$. Equivalently the branch index $(m-4)/4$ tends to $-1/4$.
\end{proof}

\subsection{Projective and logarithmic tests}
The preceding obstruction concerns raw coefficients. The possible pole at the next weight of the original branch disappears in the projective coordinate. In fact
\[
 p[z^{p+3}]\big(B(z)/A(z)\big)\equiv pB_{p+3}-a_p pB_p\equiv0\pmod p .
\]
For the first equality, a term with $B_i$ needs $i\ge4$. If a factor from $1/A$ uses degree at least $p$, the total exceeds $p+3$. All degrees below $p$ are integral by $L_0(d)\ge p-1$ for $d\ge p-1$. As $1/A=1-a_p z^3+O(z^5)$, only the two indicated terms can contribute a pole. The second equality is \eqref{pole:formula} at $j=0,3$.

Let $\chi=(p/3)$ and $\psi=\chi_{-3}$. Denote the candidate KL values by
\[
 D_k=\frac{\chi}{6}3^k L_p(k,\psi\omega_p^{1-k})
 \qquad(k\ge2\ \text{even}).
\]
Thus $D_4=B_4$. They satisfy $D_{p+3}\equiv D_4\bmod p$ by the integral measure, or directly by the centered harmonic sums below. For the determinant-one row normalization
\[
 N(z)=\begin{pmatrix} A(z)&B(z)\\-B(-z)/27&A(-z)\end{pmatrix}
\]
the lower row follows by dividing the second row of $T(z/p)$ by its determinant and using the reflection identity in \cite[Theorem 2.1]{II} with $c=-27$. Set $Z=\operatorname{tr}(N)/2-1=O(z^6)$. Cayley--Hamilton gives
\[
 (\log N)_{12}=B(z)(1-Z/3+O(Z^2)).
\]
Indeed for $u$ with $\cosh u=1+Z$ the scalar factor is $u/\sinh u$, an even power series in $u$ with the stated expansion. Equivalently the identity follows from the two formal eigenvalues $e^{\pm u}$ by interpolation of the logarithm.

The following entries are represented modulo $p^2$ except that both columns multiplied by $p$ are modulo $p^3$. Set $m=p+3$.
\[
\begin{array}{c|rr|rrr}
 p&D_4&D_m&pB_m &[z^m](B/A)&p[z^m](\log N)_{12}\\\hline
 5&16&21&82&18&82\\
 7&18&11&317&30&198
\end{array}
\]
Thus the normalized matrix logarithm still has a pole at the next weight in both examples. The projective coefficient violates the elementary Kummer congruence at both primes. These tests exclude the specified identifications. They leave open other ways to use the full transfer.

\subsection{Exact computation}
For completeness let $V$ satisfy the same recurrence as $Y$ for $n\ge1$, with $V_0=0$, $V_1=27$. Write
\[
 H_n=\begin{pmatrix}Y_n&V_n\\Y_{n-1}&V_{n-1}\end{pmatrix},\qquad
 \det H_n=(-27)^n/n^3.
\]
With $L(y)$ the companion step, put $M_n(x)=L(n-1+x)\cdots L(x)$. The first column at $x=0$ and the leading degree-three term of its second column are the two columns of $H_n$, since $L_{12}(x)=27x^3/(1+x)^3$. The determinant follows by the step recurrence. The identity $M_{pn}(px)T(x)=T(n+x)M_n(x)$ and $B_3=0$ imply
\[
 T(n)=H_{pn}\operatorname{diag}(1,\chi p^3)H_n^{-1}.
\]
Choose $H=m+4$ and $D=\lceil H(p-1)/(p-2)\rceil$. Interpolate at $0,\ldots,D$ using exact rational divided differences, reducing each Newton coefficient only after division, modulo $p^H$. By the coefficient bound of \cite[Theorem 2.1]{II} the omitted terms in $y$ have valuation at least $H$. Their remainders after division by the monic polynomial of the nodes retain that precision. Dividing the coefficient of $y^i$ by $p^i$ leaves precision $H-i$. For $p=5,7$ a product through degree $p+3$ contains at most one factor with a negative valuation, which is bounded below by $-1$. Thus the retained precision suffices for the table. At $p=5$ one obtains $A_3\equiv104$ and $5B_5\equiv48\bmod125$. In particular $5B_8-A_3(5B_5)\equiv90\bmod125$.

Finally for $q=p^2$ the comparison values are obtained from \cite[Section 13]{II} by
\[
 D_k\equiv\frac{\chi}{3}
 \left(\sum_{1\le n<q/3}^{*}n^{-k}
       -\frac13\sum_{1\le n<q}^{*}n^{-k}\right)\pmod {p^2}.
\]
The program \texttt{check\_poles.py} checks the table, the real logarithmic identity modulo $p^3$ at nine primes and 429 instances of \eqref{pole:formula}. In particular the second residues at $m=8,28,128$ for $p=5$ are $2,3,2$, giving pole orders $1,6,31$.

\section{Two classical divisibilities and a different set of exceptional primes}\label{exc}
We give a criterion for the full expected denominator on the progression $p^a+3$. It separates the vanishing of the quartic coefficient from the loss of the leading factorial residue. Put
\[
 U_0=0,\quad U_1=1,\quad U_{n+2}=4U_{n+1}-U_n,\quad
 h_p=\sum_{i=1}^{p-1}\frac1i,\quad
 \eta=\left(\frac3p\right).
\]
These Lucas numbers $U_n$ are unrelated to the triangular sequence. In this section a Wolstenholme prime means $h_p\equiv0\bmod p^3$. The Lucas divisibility for $(4,1)$ means $p^2\mid U_{p-\eta}$.

\begin{theorem}[Exact leading denominator criterion]\label{criterion}
For every $p\ge5$, $a\ge1$, $m=p^a+3$ and $r=p^{a-1}$,
\begin{equation}\label{test}
 p^r r!\,B_m\equiv
       -6\,\eta^{a-1}\frac{h_p}{p^2}\frac{U_{p-\eta}}{p}\pmod p.
\end{equation}
Consequently
\begin{equation}\label{iff}
 \vp(B_{p^a+3})=-\frac{p^a-1}{p-1}
 \quad\Longleftrightarrow\quad
 h_p\not\equiv0\bmod p^3\ \text{ and }\ p^2\nmid U_{p-\eta}.
\end{equation}
If either divisibility holds, the valuation is at least one larger than the displayed lower bound. The corresponding equality for $B_{p^a}$ requires only $p^2\nmid U_{p-\eta}$.
\end{theorem}
\begin{proof}
Write $S_i(h)=\sum_{1\le u<p^h}^{*}u^{-i}$. For $p\ge5$ the sums $S_2(1)$ and $S_3(1)$ vanish modulo $p$ by summing powers in $\Fp^\times$. The same holds for $S_3(h)$ by lifting residues. Expanding $(u+p^h t)^{-2}$ and summing over $0\le t<p$ gives
\[
 S_2(h+1)\equiv pS_2(h)\pmod {p^{h+2}}.
\]
Indeed the linear term has a factor $p^h(\sum t)S_3(h)$, the quadratic term contains $p^{2h}\sum t^2$, and the higher terms contain $p^{3h}$. Both $\sum t$ and $\sum t^2$ are divisible by $p$. Hence
\[
 \mathfrak l_p=\lim_{h\to\infty}\frac{S_2(h)}{2p^h}
              \equiv\frac{S_2(1)}{2p}\pmod p.
\]
Reflection $i\mapsto p-i$ gives $2h_p\equiv-pS_2(1)-p^2S_3(1)\bmod p^3$. In particular $h_p\in p^2\Zp$. The cubic formula of \cite[Theorem A]{II} now gives
\begin{equation}\label{cubic}
 a_p=-\tfrac43\mathfrak l_p\equiv\tfrac43 h_p/p^2\bmod p .
\end{equation}

On the other side, $\epsilon=2+s$ has norm one and
\[
 U_n=\frac{\epsilon^n-\epsilon^{-n}}{2s}.
\]
Frobenius gives $\epsilon^{p-\eta}\equiv1\bmod p$. Write this power as $1+pz$. Then $U_{p-\eta}/p\equiv z/s\bmod p$. Its logarithm divided by $ps$ has the same reduction, and by Proposition~\ref{pole:quadratic} equals $L_p(1,\chi_{12})$. Substitution of these two evaluations in Corollary~\ref{pole:infinite} gives \eqref{test}. The factor $-6$ is a unit. Finally $\vp(p^r r!)=r+(r-1)/(p-1)=(p^a-1)/(p-1)$ by the factorial valuation formula. This proves all the assertions.
\end{proof}

\subsection{The original exceptional quartic primes}
In the notation of \cite[Sections 12--13]{II}, the two identified primes have $\vp(\delta_p)=1$. Their vanishing modulo $p$ is also checked directly here. Put $b_p=-9a_p L_p(1,\chi_{12})/2\bmod p$. All columns of the following table except $\eta$ are least nonnegative residues.
\begin{center}\small
\begin{tabular}{@{}rrrrrrr@{}}\toprule
$p$ & $\eta$ & $\mathfrak l_p$ & $a_p$ & $L_p(1,\chi_{12})$ & $\delta_p$ & $b_p$\\\midrule
185641 & 1 & 47925 & 121741 & 180476 & 0 & 117891\\
1646149 & 1 & 1397296 & 331804 & 1631338 & 0 & 205032\\\bottomrule
\end{tabular}
\end{center}
Here $\mathfrak l_p$ is computed using $S_2(1)$ modulo $p^2$, the real value by the four intervals in Proposition~\ref{pole:quadratic}, and $\delta_p$ by $\sum_{j<p/3}j^{-4}/3\bmod p$ since $p>5$. An independent calculation uses the real quadratic unit and direct modular inverses. Since $\eta=1$, we obtain for \emph{all} $a\ge1$ the two congruences
\[
 p^r r!\,B_{p^a+3}\equiv
 \begin{cases}
 117891 &\pmod {185641},\quad p=185641,\\
 205032 &\pmod {1646149},\quad p=1646149 .
 \end{cases}
\]
Thus the original exceptional primes have the full denominator at these higher weights. Even the factorial sequence $m!B_m$ cannot be a sequence of moments of an integral measure on that weight class at these two primes. Its value at $m=4$ is zero modulo $p$, while its values at $m=p^a+3$ are units. The integrands $x^{-m}$ agree modulo $p$ on $\Zp^\times$ whenever the weights are congruent modulo $p-1$.

\subsection{A second family of witnesses}
Define an Euler quotient $q=(\eta\,3^{(p-1)/2}-1)/p\bmod p$, and $u=U_{p-\eta}/p\bmod p$. The symbol $q$ in this subsection denotes this residue only. Since $\rho=3s\epsilon$ and
\[
 \frac{(3s)^p}{\varphi(3s)}
      =(\eta\,3^{(p-1)/2})^3,
\]
the critical constant is $C=-3q-su$ in $\OO/p\OO$. Write $[t]$ for the coordinate along $t$ in the basis $1,t$, and put $w=3q$. Then
\begin{equation}\label{C4}
       E_p=[t]C^4=18wu(w^2+3u^2)\in\Fp .
\end{equation}
This follows by squaring twice and using $s=(3+9t)/2$. For $m=4p^a$, $r=4p^{a-1}$, Theorem~\ref{pole:law} applies with $j=0$ and digit sum four. Consequently
\begin{equation}\label{alternate}
 p^r r!\,B_{4p^a}\equiv\eta^{a-1}E_p\pmod p.
\end{equation}
If $E_p\ne0$ this gives $\vp(B_{4p^a})=-4(p^a-1)/(p-1)$, regardless of the cubic value. Note that both progressions in \eqref{test} and \eqref{alternate} are in the weight-four class.

\begin{proposition}[A necessary condition for boundedness at any larger prime]\label{necessary}
Let $p\ge7$. If the raw entries are bounded on $m\equiv4\bmod p-1$, then either
\begin{enumerate}
\item $q=u=0$ in $\Fp$, or
\item $E_p=0$, $\delta_p\equiv0\bmod p$ and at least one of the Wolstenholme or Lucas divisibilities in Theorem~\ref{criterion} holds.
\end{enumerate}
The same necessary condition applies after multiplying by any fixed nonzero rational function of the weight.
\end{proposition}
\begin{proof}
Equations \eqref{alternate} and \eqref{test} force $E_p=0$ and $a_pu=0$. If $C=0$, its two coordinates in the basis $1,s$ give the first alternative. Otherwise $C^4$ is a nonzero scalar since $E_p=0$ and the quadratic algebra modulo $p$ is reduced. Put
\[
 r=4(p-1)p^{a-1},\qquad m=rp+4 .
\]
The digit sum of $r$ is $p-1$ because $4(p-1)=3p+(p-4)$. Thus $s_p(m)=p+3\le2p-4$. Since $C^r=1$ in the residue algebra, Theorem~\ref{pole:law} gives $p^r r!B_m\equiv B_4\bmod p$. If $B_4$ is a unit, the valuation is $-(4p^a-1)$, contradicting boundedness. Along this progression a nonzero rational factor has valuation $O(a)$ by factoring its order at $4$. The two preceding families obey the same estimate at their respective limits.
\end{proof}

\begin{theorem}[Finite prime range, infinite weight progressions]\label{census}
For every prime $5\le p\le20\,000\,000$, the normalized raw entries $B_m$ are unbounded in $p$-adic norm on $m\equiv4\bmod p-1$. Multiplication by any fixed nonzero rational function of $m$ over $\Qp$ cannot make the full sequence bounded. More precisely, for every $a\ge1$ one has the following witnesses.
\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
Primes & Weight $m$ & $\vp(B_m)$\\\midrule
$11,31,337,43591,1006003$ & $p^a+3$ & $-(p^a-1)/(p-1)$\\
$103$ & $(p-1)p^a+4$ & $-(p^a-1)$\\
All other primes in range & $4p^a$ & $-4(p^a-1)/(p-1)$\\\bottomrule
\end{tabular}
\end{center}
\end{theorem}
\begin{proof}
This is a computer-assisted result. The programs and the finite certificate described below use the following exhaustive residue calculation. Of $1\,270\,605$ primes in the interval, $u=0$ only at $103$, $q=0$ only at $11,1006003$, and $E_p=0$ precisely at
\[
                11,\quad31,\quad103,\quad337,\quad43591,\quad1006003.
\]
Thus \eqref{alternate} suffices off this set. At the five exceptions with $u\ne0$ direct use of \eqref{cubic} gives
\begin{center}\small
\begin{tabular}{@{}rrrr@{}}\toprule
$p$ & $a_p$ & $u$ & $-9a_pu/2$\\\midrule
11 &8&6&4\\
31 &11&15&17\\
337 &300&137&63\\
43591 &14462&21411&23437\\
1006003 &453866&256157&589830\\\bottomrule
\end{tabular}
\end{center}
Use \eqref{test} for these five. For $p=103$ the critical constant $C=30$ is a scalar unit and $B_4\equiv22\bmod p$ by the partial reciprocal sum. Take $j=4$, $r=(p-1)p^{a-1}$. The digit sum of $rp+4$ is $p+3\le2p-4$, and $C^r=1$ in the residue algebra. Theorem~\ref{pole:law} gives $p^r r! B_{rp+4}\equiv22\bmod p$. Legendre's formula gives $\vp(p^r r!)=p^a-1$. Finally the three weights converge $p$-adically to $3,4,0$, respectively. Factoring the order of a nonzero rational function at the relevant limit shows a valuation $O(a)$ along each progression, apart from finitely many zeros or poles. The denominator orders grow exponentially in $a$.
\end{proof}

This proof uses no external census of Wolstenholme primes. As a separate comparison, the range in \cite{MR} contains our interval and gives $16843,2124679$ as its Wolstenholme primes. Together with the $u$ scan and Theorem~\ref{criterion}, this makes $103,16843,2124679$ the exceptions to the \emph{particular} denominator equality on $p^a+3$ in our interval. The two Wolstenholme residues were checked here using $S_2(1)$, and their values of $E_p$ are $8800$ and $972144$. This identifies three distinct tests in the prime variable. The quartic, cubic and real quadratic divisibilities need not agree.

\section{Numerical certification and reproducibility}\label{num}
All programs in the accompanying archive operate on integers, rational numbers or explicit finite rings. They use no floating-point approximations for arithmetic tests. The graphics processor used for the independent modular eliminations and the two arithmetic scans was an NVIDIA GeForce RTX 3050 Laptop GPU with 6 GB of memory and CuPy 14.2.0. The subsequent checks on a CPU use different elimination or recurrence algorithms.

\subsection{Reconstruction from sample values}
The program \texttt{inverse\_gpu.py} generates the data $T(n)$ by the exact frame formula in Section~\ref{pole:real}. The solver receives the array of samples and the degree bound. Put $d=3p$ and take $3(d+1)$ consecutive equations of matrices, beginning at $1$. The resulting scalar matrix has $12(d+1)$ rows and $7(d+1)$ columns. For this rank calculation we fix the \emph{leading} coefficient of $U_{21}$ to one. We reduce the rational frames at the auxiliary prime $1000003$. This auxiliary reduction certifies a rank over the rationals. The largest index required is $97\cdot877=85069$, and the determinants of the frames are units at the auxiliary prime. Thus the entries reduce without denominator loss.

The device selects a nonzero pivot in each column, interchanges and normalizes rows, and performs modular elimination using unsigned 64-bit products. Back substitution is checked against every original equation. The row reduction of \texttt{verify\_cpu.py} uses FLINT independently on the same matrix. The rank is $7(d+1)-1$ in each of the nineteen cases
\[
 5,7,11,13,17,19,23,29,31,37,41,43,47,53,59,61,73,83,97.
\]
For $97$ this is rank $2043$ in size $3504$ by $2044$. A nonzero minor modulo this auxiliary prime is a nonzero rational minor. The known pair of polynomials gives the other rank inequality. The two solvers also give identical coefficient digests. Only after solving do we check the monic denominator $\prod_{r=1}^p(y+r/p)^3$ and recovered step. These examples demonstrate shorter sample lengths than \eqref{bound} without establishing a new uniform bound.

\subsection{Checks of the two logarithmic constructions}
The program \texttt{verify\_bridge.py} checks 171 block moments from the recovered denominator formula, including characters of orders $2,3,4,6$. It separately checks 120 even-weight moments on all three Cooper rows at $5,7,11,13$ modulo $p^3$. To form the determinant samples without using the projected formula let $D_K(x)=\det K(x)$. Iterating the determinant identity and canceling the two order-two zeros at the origin gives
\[
 \frac{\Delta(n)}{\Delta(0)}
    =p^2\,\frac{\prod_{i=1}^{pn-1}D_K(i)}{\prod_{i=1}^{n-1}D_K(i)}
             \quad(n\ge1).
\]
The unprojected logarithm is interpolated from these rational observations and divided by the multipliers in \eqref{ell} with guard digits. Each moment is compared with the centered interval sum at level three. For integer interpolation through degree $D_1$ input errors can lose $\vp(D_1!)$ digits. The analytic tail causes no such additional loss because monomial remainders modulo the monic polynomial of the nodes are integral. The cutoff follows from \eqref{gdef} as in Section~\ref{cooper}. The auxiliary sign pairs were checked by direct recurrence as well.

\subsection{The scan and the exceptional lift at 103}
The device and CPU programs independently enumerate primes in $[5,20\,000\,000]$ using whole and odd-only sieves. On the device compute $(2+s)^{p-\eta}$ by repeated squaring in $(\Z/p^2)[s]/(s^2-3)$. Represent each coefficient by two digits $x+pX$. For example the scalar part of the square of $(x+pX)+(y+pY)s$ has low digit $(x^2+3y^2)\bmod p$ and high digit
\[
 \left(\floor{(x^2+3y^2)/p}+2xX+6yY\right)\bmod p .
\]
All intermediate products in the program are bounded by $20p^2$ after the indicated reductions, well below the 64-bit limit in the stated range. The coefficient of $s$ gives $U_{p-\eta}$ modulo $p^2$. The base-three Euler quotient is obtained by a second exponentiation. The CPU uses big integers and the doubling identities
\[
 U_{2n}=U_n(2U_{n+1}-4U_n),\qquad
 U_{2n+1}=U_{n+1}^2-U_n^2,
\]
which follow by writing the two sides in powers of $\epsilon$. It computes the fourth power in the quadratic basis independently of the product formula \eqref{C4}. The concatenated arrays of $u,q,E_p$, each in increasing prime order as unsigned little-endian 32-bit residues, give the same SHA-256 digest on both runs.
\begin{center}\small\ttfamily
 b3ae2f0367430e6fe5ad2e9425e1fb2e0846c52c5691e0d811622ef9bc972cbb
\end{center}
The digest checks agreement of the archived computations. The verification program recomputes all residues and tests the exceptional cases explicitly. An additional GPU calculation at the original quartic primes computes the real value by interval sums and the harmonic sum with one lifted inverse square. For $as=1+pt$, $a^{-2}\equiv s^2(1-2pt)\bmod p^2$. The CPU comparison uses modular inverses and powers of $\epsilon$ directly.

For $p=103$ the general statement gives a gain of at least one digit at $m=103,106$. We computed the actual coefficients by replacing either frame solution $Y_n$ by $F_n=(n!)^3Y_n$. Then
\[
 F_{n+1}=(2n+1)(9n(n+1)+3)F_n+27n^6 F_{n-1}.
\]
Use $H=112$ and again $118$ as precision in the original $y$ variable, with respective interpolation cutoffs $D=114,120$. In addition to $\vp(D!)$ guard digits for the interpolation we reserve $3\vp((pD)!D!)$ for the two scaled columns in the numerator. Removing the factorial parts before unit division gives
\[
 (103B_4,103B_{103},103B_{106})
     \equiv(28243424,34899078,92352581)\pmod {103^4}.
\]
Thus $B_4,B_{103},B_{106}$ have valuation zero, with residues $22,59,12$. The predicted gain is exactly one digit in the two higher degrees. The Kummer test for $B_{106}$ still fails since $12\ne22$ modulo $103$.

\section{Conclusions and remaining questions}
The rational inverse problem and the direct interpolation of raw entries have different answers. Theorem~\ref{syzygy} and Proposition~\ref{samples} extract the recurrence and its pole polynomial. The character transform then gives the whole branch. For the Cooper rows the determinant germ itself suffices by Theorem~\ref{det}. The triangular determinant is a constant times an exponential of a linear function by \cite[Theorem 2.1]{II}. Its logarithm has no terms of degrees at least two. The proof uses the matrix in the fixed companion basis.

The factorial law identifies a second arithmetic contribution to the raw coefficients. It is a residue formula at weight one of the real character of conductor twelve. The formula by itself does not identify all higher digits with that real branch. Likewise the universal pole divisor does not prove a decomposition of individual higher periods into depth-one $L$-values. Such a decomposition, or a canonical subtraction of the critical exponential retaining the original periods, would be stronger. The finite census in Theorem~\ref{census} leaves open the distribution
of the divisibilities in \eqref{iff} beyond its range. The radius
criteria in \cite{VI} address boundedness separately, and its
moment obstruction applies even when a denominator test is
inconclusive. The resulting inverse question is still meaningful.
If the original coefficients fail to form a moment sequence, can
one nevertheless recover the matrix from just one of their weight
classes? \cite{VII} answers this question by translation.

\clearpage
\section*{Code and reproducibility}
The computational supplement \cite{aperyCode} is identified by
DOI \nolinkurl{10.5281/zenodo.25640293}. All paths below are relative
to the extracted archive. We used Python 3.12 with assertions enabled.
The top-level manifest records the SHA-256 digest of each distributed
file. The archived output is in \nolinkurl{logs/} and in the individual
calculation directories. The commands below use a working copy.

\paragraph{The two stages of recovery.}
In \nolinkurl{software/V/}, \texttt{python reproduce.py --standard}
checks the file manifest and runs the determinant comparison
in \nolinkurl{verify_bridge.py}, the pole check, the exceptional
calculation at $103$ and the exceptional and Lucas tests. Each
program is matched to its own text transcript. Omitting
\texttt{--standard} adds \nolinkurl{verify_cpu.py}, the longer
CPU calculation. The optional \texttt{--gpu} compares the three
device outputs, excluding variable timing or device fields where
appropriate. It requires the environment specified in the local
README. The finite tests concern the arithmetic inputs to the
inverse procedure. Sharpness over the stated class uses the
examples in the proofs.

\section*{Provenance}
ChatGPT and Codex assisted with mathematical development, exposition,
programming and checks. This manuscript is available for review.
Independent human verification remains outstanding.

\clearpage
\section*{Guide to the results}
The rational step and the determinant provide separate inputs to character projection. The factorial calculation asks whether one can omit that projection.

The first table locates the principal arguments for the introductory statements. The second groups all numbered theorems, propositions, lemmas and corollaries in the development by the question they address. Each number links to the statement. The order within a group follows the text.

\begin{center}\small
\begin{tabular}{@{}p{.34\linewidth}p{.60\linewidth}@{}}
\toprule
Introduction & Main arguments\\\midrule
Theorem A & \ref{syzygy}, \ref{samples}, \ref{interpolate}, \ref{six}, \ref{pole:law}, \ref{pole:infinite}\\[3pt]
Theorem B & \ref{det}, \ref{cross}\\[3pt]
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}p{.51\linewidth}p{.43\linewidth}@{}}
\toprule
Part of the argument & Results\\\midrule
Singularities and projective rigidity & \ref{poles}, \ref{orbit}, \ref{direction}\\[3pt]
Recovery from a finite set of samples & \ref{syzygy}, \ref{marked}, \ref{samples}\\[3pt]
Translation and character projection & \ref{telescope}, \ref{interpolate}, \ref{return}\\[3pt]
Scalar constants and the determinant route & \ref{six}, \ref{det}, \ref{cross}\\[3pt]
Factorial residues and the quadratic unit & \ref{pole:law}, \ref{pole:quadratic}, \ref{pole:infinite}\\[3pt]
Denominator tests and the finite prime range & \ref{criterion}, \ref{necessary}, \ref{census}\\[3pt]
\bottomrule
\end{tabular}
\end{center}

\end{document}